\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\definecolor{ink}{RGB}{21,59,79}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={Maximal Galois groups of even Bernoulli polynomials},pdfauthor={Sultan Zhanakhmetov}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ee}{\mathrm e}
\title{\color{ink}\LARGE\bfseries Maximal Galois groups of\\even Bernoulli polynomials\\[5pt]\large Two constructions and a quantitative lower bound}
\author{Sultan Zhanakhmetov\\[3pt]\small\texttt{sultan.zhanakhmetov@gmail.com}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that for at least $cX/(\log X)^2$ distinct even degrees $2n\le X$, the Bernoulli polynomial $B_{2n}$ is irreducible over the rationals and has Galois group $C_2\wr S_n$, the largest group compatible with reflection about $1/2$. Here $c>0$ is absolute and $X$ is sufficiently large. For the degrees we construct, an inertia element at an odd prime forces the full symmetric action on pairs once irreducibility is known. We give two ways to certify irreducibility. The first uses a dyadic Newton polygon. The second combines two odd primes and gives the stated bound. To count distinct degrees we select prime divisors of two complementary factors by coloring and apply the distribution theorem of Fouvry and Radziwi\l\l\ to two mixed moments.
\end{abstract}
\section{Introduction}
Define $B_j(X)$ by
\[
 \frac{t e^{Xt}}{e^t-1}=\sum_{j\ge0}B_j(X)\frac{t^j}{j!},
 \qquad B_j=B_j(0).
\]
Throughout, $\Gal(f/\Q)$ denotes the Galois group of the splitting field acting on the roots of $f$. The identity $B_{2n}(1-X)=B_{2n}(X)$ gives a monic polynomial $F_n\in\Q[U]$ with
\[
 B_{2n}(X)=F_n\big((X-\tfrac12)^2\big).
\]
Since $B_{2n}(1/2)=(2^{1-2n}-1)B_{2n}\ne0$, the involution has no fixed root. When the roots are distinct, the largest possible group preserving the pairing is $C_2\wr S_n=(C_2)^n\rtimes S_n$, of order $2^n n!$.

\begin{theorem}\label{main}
Let $A(X)$ count even integers $2\le N=2n\le X$ for which $B_N$ is irreducible over $\Q$ and its Galois group on the roots is $C_2\wr S_n$. Then
\[
 A(X)\gg X/(\log X)^2 .
\]
\end{theorem}

The proof counts degrees, including each degree only once. It gives an explicit certificate for each degree it constructs. The lower bound leaves open whether these groups occur for a positive proportion of even degrees.

\begin{theorem}[Two primes]\label{pair}
Let $p\equiv7\bmod12$ and $L\equiv5\bmod12$ be primes. Put $u=(p-1)/2$, $m=(L-1)/2$, and suppose $(u,m)=1$. Let $1\le q<m$ satisfy $uq\equiv-1\bmod m$ and put $k=(uq+1)/m$. If $5\le q<p$ and $k<L$, then
\[
 N=q(p-1)+2=k(L-1)
\]
has both properties in Theorem~\ref{main}.
\end{theorem}

For example, $p=127$ and $L=101$ give $q=23$, $k=29$ and $N=2900$. The prime $p=139$ with the same $L$ gives the same degree. This duplication explains why just counting pairs of primes does not suffice.

The following alternative needs only one odd prime. Its proof and its count are independent of the analytic argument for Theorem~\ref{main}.
\begin{theorem}\label{crit}
Let $M=2^k$, $k\ge3$, and let $p<M$ be a prime congruent to $7$ modulo $12$. Write $u=(p-1)/2$ and let $q$ be the unique integer in $[1,M-1]$ such that $uq\equiv-1\pmod M$. If $5\le q<p$, put
\[
 N=q(p-1)+2,\qquad n=N/2.
\]
Then $B_N$ is irreducible over $\Q$ and $\Gal(B_N/\Q)=C_2\wr S_n$ up to a choice of labels for the pairs.
\end{theorem}
\begin{theorem}\label{count}
Let $A_2(X)$ count the distinct degrees $N\le X$ produced by Theorem~\ref{crit} as $k$ and $p$ vary. For all sufficiently large $X$,
\[
 \frac{\sqrt X}{(\log X)^7}\ll A_2(X)\ll\sqrt{\frac{X}{\log X}},
\]
with absolute implied constants.
\end{theorem}

\paragraph{Background and method.}
The irreducibility question for even Bernoulli polynomials has a long history, including work of Carlitz \cite{Carlitz} and Brillhart \cite{Brillhart}. McCarthy \cite{Mc} characterized the Eisenstein case in terms of digit sums. Kimura \cite{Kim} and Adelberg \cite{Ad} studied the degrees of irreducible factors via local information. For the analogous pairing problem for Legendre polynomials see Cullinan and Hajir \cite{CH}. Patel and Siksek \cite[Proposition 3.1 and Lemma 4.1]{PS} exhibit an element acting without fixed points on the roots of each even Bernoulli polynomial and describe its dyadic Newton polygon. Here we use a translated dyadic calculation to control every local factor. At the odd prime we treat the remainder $2$ directly, a boundary case of the approach to factor degrees in \cite{SZ}. We apply Jordan's classical theorem on multiple transitivity to the action on pairs. A different power of the same inertia element gives a product of disjoint transpositions with small support. These two facts let us avoid the classification of finite simple groups in the group-theoretic step. We use neither a density theorem for irreducibility nor a hypothesis on zeros of zeta functions.

For Theorem~\ref{main} we start with $mk-uq=1$. From many solutions we select a subfamily in which each complementary factor $k,q$ supplies a prime that divides none of the corresponding retained divisors $m,u$. This turns two counts of repeated representations into unbalanced convolutions with a prime variable. The absolute values in the distribution theorem of Fouvry and Radziwi\l\l\ \cite[Corollary 1.1(ii)]{FR} allow us to restrict the moduli to shifted primes. We do not need a second moment for the full representation function.

\section{Local calculations}
Normalize $v_l(l)=1$ for each prime $l$. We use the Newton polygon theorem and the standard ramification facts for local fields \cite{Serre}. A slope of reduced denominator $D$ accounts for roots of local degree divisible by $D$, since the value group of a field of ramification index $e$ is $e^{-1}\Z$. This argument also applies to the valuation of $\theta-z$ when $z$ is integral in a finite unramified extension $L$ of $\Q_l$. Indeed $L(\theta)/\Q_l(\theta)$ is unramified, so that adjoining $z$ does not change the absolute ramification index.

\begin{lemma}\label{two}
If $N=2^a w$ with $a\ge2$ and $w$ odd, every irreducible factor of $B_N$ over $\Q_2$ has degree divisible by $2^a$.
\end{lemma}
\begin{proof}
By von Staudt--Clausen, $lB_j$ is $l$-integral for every $j$ and every prime $l$, with $B_1=-1/2$ handled separately. We use the multiplication identity
\begin{equation}\label{distribution}
 lB_N(X)=\sum_{j=0}^N\binom Nj l^j B_j\sum_{i=0}^{l-1}(X+i)^{N-j},
\end{equation}
which follows from the generating function. Take $l=2$. The term $j=1$ vanishes modulo four because $4\mid N$. The term $j=2$ contains the factor $(2/3)\binom N2$, divisible by four since $\binom N2$ is even. The term $j=3$ is zero, and $v_2(2^j B_j)\ge j-1$ for $j\ge4$. Only the term $j=0$ remains, giving
\begin{equation}\label{binary}
 2B_N(X)\equiv X^N+(X+1)^N\pmod4 .
\end{equation}

Modulo two the right side is $(X^w+(X+1)^w)^{2^a}$. The inner polynomial has degree $w-1$ and its $w-1$ distinct roots lift to
$\beta=1/(\xi-1)$, where $\xi\ne1$ ranges over the $w$-th roots of unity in an unramified extension. Since $\beta+1=\xi\beta$, \eqref{binary} gives
$2B_N(\beta)\equiv2\beta^N\bmod4$, of valuation one. After translation by $\beta$, the first unit coefficient has index $2^a$. Thus every root in this residue class has $v_2(\theta-\beta)=1/2^a$.
The final edge of the untranslated polygon runs from $(N-2^a,0)$ to $(N,1)$ and accounts for all remaining roots. This includes the case $w=1$. Both types of slope give the required divisibility.
\end{proof}

\begin{lemma}\label{odd}
Let $p\equiv7\bmod12$ be prime, let $5\le q<p$ be odd, and put $N=q(p-1)+2=2n$. Write $\ell=n-p$. Over $\Q_p$ there is one totally ramified irreducible factor of degree $2\ell$ and there are $p$ totally ramified quadratic factors, one at each residue $a\in\F_p$. Inertia contains an element acting on the roots of $B_N$ and on the pairs, respectively, with cycle types
\[
 (2\ell)(2)^p,\qquad
 (\ell)(2)^{(p-1)/2}(1).
\]
Exponents on cycle lengths denote multiplicities.
\end{lemma}
\begin{proof}
By \eqref{distribution}, with $Y=X^p-X$, we have
\begin{equation}\label{oddred}
 pB_N(X)\equiv\sum_{i=0}^{p-1}(X+i)^N
 \equiv-\binom{q-1}{2}Y^2\pmod p.
\end{equation}
In fact, putting $z=X+i$, expand $z^N=z^{p-q+2}(z+Y)^{q-1}$ in characteristic $p$. The exponents of $z$ lie between $p-q+2$ and $p+1<2(p-1)$. Only $p-1$ contributes after summing over $i$, since $\sum_i i^{p-1}=-1$ in $\F_p$ and $\binom{j}{p-1}$ vanishes modulo $p$ for $p\le j\le p+1$. This proves \eqref{oddred}, whose scalar is a unit.

The leading coefficient of $pB_N$ has valuation one. Its last unit coefficient is at $2p$. The edge from $(2p,0)$ to $(N,1)$ has length $N-2p=2\ell=(q-2)(p-1)$. The denominator of its slope forces all these roots into a single irreducible factor of that degree and ramification index.

For the integral roots we need the valuation of the translated constant term. Since $N\equiv2\bmod(p-1)$, $p\ge7$ and $N\equiv 2-q\not\equiv0\bmod p$, Kummer's congruence \cite{Washington} gives $B_N/N\equiv B_2/2\bmod p$. Both Euler factors are $1$ modulo $p$. For $0\le a<p$, the identity $B_N(X+1)-B_N(X)=NX^{N-1}$ gives
\[
 \frac{B_N(a)}{N}\equiv\frac1{12}+\sum_{i=0}^{a-1}i
 =\frac{B_2(a)}2\pmod p.
\]
The discriminant of $B_2(X)=X^2-X+1/6$ is $1/3$, a nonsquare modulo $p$ by quadratic reciprocity for $p\equiv7\bmod12$. Hence $v_p(pB_N(a))=1$. By \eqref{oddred} the first unit coefficient after translation is at index two. The descending edge has length two and drop one, giving a totally ramified quadratic factor in each of the $p$ classes. The degrees account for all $N$ roots.

All these extensions are tame since $p\nmid 2\ell$. Their normal closures and compositum are tame as well. In the local splitting field inertia is cyclic and acts transitively on the roots of each factor, since each root field is totally ramified. Equivalently, the inertia orbit size is the ramification index of the root field. One generator therefore has the stated cycle type on the original roots. We view it in the global group through a decomposition group at $p$.

The involution $\theta\mapsto1-\theta$ commutes with this generator. On the unique long cycle it acts by the half turn, since it has no fixed root. It interchanges the quadratic classes at $a$ and $1-a$ unless $a=1/2$ in $\F_p$. Each exchanged pair of classes gives a transposition on the pairs of roots. The central class gives one fixed pair.
\end{proof}
\section{The two permutation actions}
\begin{lemma}\label{group}
Under the assumptions of Lemma~\ref{odd}, if $B_N$ is irreducible over $\Q$, its group is $C_2\wr S_n$.
\end{lemma}
\begin{proof}
Irreducibility gives transitivity on roots and hence on pairs. As $q$ and $(p-1)/2$ are odd, $n$ is even.

\emph{Primitivity on pairs.}
Let $\sigma$ be the inertia element in Lemma~\ref{odd}. As $n$ is even and $p$ is odd, $\ell=n-p$ is odd. The square of $\sigma$ induces one $\ell$-cycle on pairs with $p$ fixed points. We have
\[
 2\ell>n,\qquad \gcd(n,\ell)=\gcd(n,p)=1.
\]
The inequality follows from $2(n-2p)=(q-4)(p-1)-2>0$, and coprimality follows from $2n\equiv2-q\bmod p$.

Suppose a nontrivial invariant partition has blocks of size $b$, where $1<b\le n/2$. A block containing a fixed point of the cycle is invariant under it, so it cannot meet the support of the cycle, which has size greater than $b$. Thus the support is a union of blocks and $b$ divides both $\ell$ and $n$, a contradiction.

\emph{The action on pairs.}
Let $\rho=\pi(\sigma)$ denote the induced permutation of the pairs, where $\pi$ is the action homomorphism. The primitive image contains the single cycle $\rho^2$ with $p$ fixed points. Jordan's theorem on multiple transitivity \cite[Th\'eor\`eme I]{Jordan} (see also \cite[Section 3]{Jones}) makes the image $(p+1)$-transitive.

Now $\tau=\rho^\ell$ is a product of $(p-1)/2$ disjoint transpositions. Choose a transposition $(a\,b)$ of $\tau$ and a point $c$ outside its support. By $(p-1)$-transitivity there is an element $h$ of the image sending $b$ to $c$ and fixing the other $p-2$ points of the support. Thus $h\tau h^{-1}$ replaces $(a\,b)$ by $(a\,c)$ and retains every other transposition. The product $\tau h\tau h^{-1}$ is a single $3$-cycle. By $3$-transitivity all $3$-cycles belong to the image, which therefore contains $A_n$.

Moreover $\sigma$ acts on pairs with sign
$(-1)^{\ell-1+(p-1)/2}=-1$. Thus the image on pairs is $S_n$.

\emph{Independent flips.}
Write $G=\Gal(B_N/\Q)$, recall the map $\pi:G\to S_n$, and let $K=\ker\pi\le\F_2^n$. Let $\chi$ denote the sign on the $2n$ roots and $\psi=\sgn\circ\pi$. The two characters are distinct because
\[
 \chi(\sigma)=(-1)^{2\ell-1+p}=1,\qquad \psi(\sigma)=-1.
\]
To see that $\chi$ is nontrivial, write the pairs as $1/2\pm y_i$. The product $D=\prod_i y_i$ transforms by $\chi$, since permuting entire pairs is even. But
\[
 D^2=(-1)^n B_N(1/2)= (2^{1-N}-1)B_N .
\]
The factor $2^{1-N}-1$ is a unit at $3$ since $N$ is even. By von Staudt--Clausen, $v_3(B_N)=-1$, so $D^2$ is not a square in $\Q$. Hence $D$ is not fixed by $G$.

If all elements of $K$ had even weight, $\chi$ would factor through $S_n$. Its only nontrivial character with values in $\{1,-1\}$ is the usual sign, so $\chi=\psi$, a contradiction. Thus $K$ contains an odd-weight vector. Since $n$ is even this vector has unequal coordinates. Adding its image under a transposition of two unequal coordinates gives a vector of weight two. Conjugation on $K$ induces all coordinate permutations, so $K$ contains every vector of weight two. These span the even-weight subspace. The odd-weight vector then gives $K=\F_2^n$. The image and kernel have orders $n!$ and $2^n$, respectively, so $G$ is the entire wreath product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pair}]
Since $m$ is even and $u$ is odd, $q$ is odd. We give the special case of the Carlitz--McCarthy criterion needed here. The base-$L$ digits of $N=(k-1)L+(L-k)$ sum to $L-1$. By von Staudt--Clausen, the constant term of $LB_N(X)$ is a unit at $L$. For $0<j<N$ only $(L-1)\mid j$ can prevent $LB_j$ from vanishing modulo $L$. In this case $\binom Nj\equiv0\bmod L$ by Lucas's theorem. Indeed, a proper nonzero digitwise subindex would have digit sum strictly between $0$ and $L-1$, impossible for a multiple of $L-1$. Thus the reciprocal polynomial $LX^NB_N(1/X)$ is Eisenstein at $L$, since its constant term is $L$. Lemma~\ref{group} finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{crit}]
The congruence forces $q$ odd and $M\mid n$. By Lemma~\ref{two} each rational factor has degree divisible by $2M$. A rational irreducible factor containing the long local factor from Lemma~\ref{odd} has degree at least $N-2p$. Its complement has degree at most $2p<2M$, hence degree zero. Apply Lemma~\ref{group}.
\end{proof}

\section{Counting the dyadic family}
We include the needed special case of the modular hyperbola estimate, a standard application of Kloosterman sums (see the survey \cite{Shp}). For an interval of consecutive integers we write $|I|$ for its cardinality.
\begin{lemma}\label{box}
Let $M=2^k$ and let $I,J$ be intervals of at most $M$ consecutive integers. Then
\[
 \#\{(u,q)\in I\times J:uq\equiv-1\bmod M\}
 =\frac{\varphi(M)}{M^2}|I||J|+O(\sqrt M\log^2(2M)).
\]
\end{lemma}
\begin{proof}
Write $\ee_m(t)=\exp(2\pi i t/m)$ and
$K_m(a,b)=\sum_{x\bmod m}^{*}\ee_m(ax+bx^{-1})$, where the star restricts to units. We claim
\begin{equation}\label{kloos}
 |K_M(a,b)|\ll \sqrt{M\gcd(a,b,M)} .
\end{equation}
If $D=\gcd(a,b,M)<M$, reduction to $m=M/D$ gives $K_M(a,b)=D K_m(a/D,b/D)$. For the reduced sum at least one coefficient is odd. Write $m=2^s$, $j=\lceil s/2\rceil$. For $s\ge2$ write $x=y+2^j t$ with $y$ odd modulo $2^j$ and $t$ modulo $2^{s-j}$. Since
\[
 (y+2^jt)^{-1}\equiv y^{-1}-2^jty^{-2}\pmod {2^s},
\]
the inner sum vanishes unless the reduced coefficients $A,B$ satisfy $Ay^2\equiv B\bmod 2^{s-j}$. Both must then be odd. An odd square has at most four square roots modulo a power of two. Indeed, dividing by one root reduces to $v^2\equiv1\bmod 2^h$, which for $h\ge3$ implies $v\equiv\pm1\bmod 2^{h-1}$ by factoring $(v-1)(v+1)$. The smaller moduli are immediate. There are consequently at most $4\cdot2^{2j-s}$ choices for $y$, giving a bound $4\cdot2^j$. The cases $s=1$ and $D=M$ are trivial. This proves \eqref{kloos}.

Set $\widehat I(a)=\sum_{x\in I}\ee_M(-ax)$ and likewise for $J$. Fourier inversion expresses the count as
\[
 M^{-2}\sum_{a,b\bmod M}\widehat I(a)\widehat J(b)K_M(a,-b).
\]
The zero frequency gives the main term. For every $D\mid M$, the geometric sum estimate gives
\[
 \sum_{\substack{a\bmod M,\ a\ne0\\D\mid a}}|\widehat I(a)|
 \ll (M/D)\log(2M),
\]
by summing $M/|a|$ over least absolute nonzero representatives divisible by $D$. Use $|\widehat I(0)|,|\widehat J(0)|\le M$ and majorize the square root of the gcd in \eqref{kloos} by the sum of $\sqrt D$ over common divisors of $a,b,M$. Including the two axes but excluding $(0,0)$, the error is
\[
 \ll \sqrt M\sum_{D\mid M}
 \left(\frac{\log^2(2M)}{D^{3/2}}+\frac{\log(2M)}{D^{1/2}}\right)
 \ll\sqrt M\log^2(2M),
\]
since the divisors are powers of two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}]
Take $H=M/(100\log M)$. The prime number theorem in the fixed progression $7\bmod12$, with its classical error term \cite{Dav}, gives
\[
 \#\{M-H<p<M:p\equiv7\bmod12\}
 \sim\frac{H}{4\log M}=\frac{M}{400\log^2 M}.
\]
Indeed the error $O(M\exp(-c\sqrt{\log M}))$ at either endpoint is $o(M/\log^2 M)$. Each such prime gives an odd $u=(p-1)/2$ and a unique $q$ in $[1,M-1]$. The map from these primes to $q$ is injective because inversion is a bijection on the units modulo $M$ and the $u$ are distinct in $[1,M-1]$.

If $q\ge p$, then $q\in(M-H,M)$ and $u$ belongs to an interval of length $H/2$. By Lemma~\ref{box}, even when we drop primality and the progression restriction, the number of such pairs is at most
\[
 \frac{H^2}{4M}+O(1+\sqrt M\log^2 M)
 =\frac{M}{40000\log^2 M}+o(M/\log^2 M).
\]
At most four further pairs have $q<5$. We retain a set $\mathcal A$ of $\gg M/\log^2 M$ pairs $(u,q)$ satisfying Theorem~\ref{crit}.

We now count distinct products, as two different pairs can give the same degree. Write $R(v)=\#\{(u,q)\in\mathcal A:uq=v\}$ and let $\tau$ be the divisor function. By submultiplicativity of $\tau$, Cauchy's inequality and injectivity of both projections,
\begin{align*}
 \sum_v R(v)^2
 &=\sum_{(u,q)\in\mathcal A}R(uq)
 \le\sum_{(u,q)\in\mathcal A}\tau(u)\tau(q)\\
 &\le\left(\sum_{\mathcal A}\tau(u)^2\right)^{1/2}
       \left(\sum_{\mathcal A}\tau(q)^2\right)^{1/2}
 \le \sum_{j\le M}\tau(j)^2\ll M\log^3 M .
\end{align*}
For the last bound, $\tau(j)^2\le\tau_4(j)$, where $\tau_4$ counts ordered quadruples of positive integers of product $j$. This follows on prime powers from $(a+1)^2\le\binom{a+3}{3}$. Summing over the first three entries gives $M(\sum_{i\le M}1/i)^3$ as an upper bound. A second application of Cauchy's inequality gives
\[
 \#\{v:R(v)>0\}\ge\frac{|\mathcal A|^2}{\sum_v R(v)^2}
 \gg\frac{M}{\log^7 M}.
\]
Each product gives a different $N=2v+2<M^2$. Taking $M$ to be the largest power of two at most $\sqrt X$ proves the lower bound.

For the upper bound put $Y=\sqrt{X\log X}$. Each fixed power of two $M\le Y$ gives at most $\pi_{\rm pr}(M)$ degrees, where $\pi_{\rm pr}$ counts primes, since each prime determines $q$. By the prime number theorem and geometric summation,
\[
 \sum_{2^k\le Y}\pi_{\rm pr}(2^k)\ll\sqrt Y+Y/\log Y.
\]
Here the first term covers $2^k\le\sqrt Y$. For $M>Y$, let $M_0$ be the smallest power of two exceeding $Y$. Every resulting $N$ is divisible by $2M_0$ since $M_0\mid M\mid n$. This contributes at most $X/(2M_0)$ distinct degrees in total. Adding the bounds proves the assertion.
\end{proof}

\section{Counting pairs of odd primes}\label{start}
Throughout the proof of Theorem~\ref{main}, $P$ is a large real parameter. Define
\begin{align*}
 \mathcal M&=\{(L-1)/2:P<L<1.1P,\ L\equiv5\bmod12,\ L\text{ prime}\},\\
 \mathcal U&=\{(p-1)/2:1.2P<p<1.4P,\ p\equiv7\bmod12,\ p\text{ prime}\}.
\end{align*}
For each coprime pair $(m,u)\in\mathcal M\times\mathcal U$ take the representatives
\begin{equation}\label{unit}
  mk-uq=1,\qquad 1\le q<m,\quad 1\le k<u,\qquad n=mk.
\end{equation}
Indeed $k=(uq+1)/m<u$ since $u>1$. Thus $k<L$ and $q<p$. We discard $q<5$. All remaining pairs certify $N=2n<P^2$ by Theorem~\ref{pair}, since $2mu<0.77P^2$. We call them admissible pairs.

\begin{lemma}\label{many}
The number of admissible pairs is asymptotic to
\[
 \frac{P^2}{800\log^2P}
 \prod_{l\ {\rm prime},\ l\ge5}\left(1-\frac1{(l-1)^2}\right).
\]
\end{lemma}
\begin{proof}
By the prime number theorem in fixed progressions, the two set sizes are asymptotic to $P/(40\log P)$ and $P/(20\log P)$, respectively. Since $m\equiv2\bmod6$ and $u\equiv3\bmod6$, only primes $l\ge5$ need be excluded. For fixed $Y$, the Chinese remainder theorem and the same prime number theorem give the indicated product up to $Y$ as the limiting proportion avoiding these common divisors. For $Y<l\le\sqrt P$ the Brun--Titchmarsh inequality bounds the total excluded by
\[
 \ll\frac{P^2}{\log^2P}\sum_{l>Y}\frac1{(l-1)^2}
 \ll\frac{P^2}{Y\log^2P}.
\]
For larger $l$ the bound $\sum_{\sqrt P<j\le P}(P/j+1)^2\ll P^{3/2}$ suffices. Let $Y$ tend to infinity. The product is positive. Finally $q=1,3$ allows only $O(1)$ choices of $m$ for each $u$, as $m\asymp P$ divides $uq+1\ll P$.
\end{proof}

The task is to count different values of $n$. We will use a prime factor of $k$ to remove one variable from a correlation involving divisors of $n$ and $n-1$. We also need a prime factor of $q$ for the reverse correlation. All constants below are absolute after a single small exponent $\delta$ is fixed.

\section{Primes dividing the complementary factors}
Put $z=P^{1/40}$, fix $0<\delta<1/40$, and let
\[
 \mathcal J=\{l\text{ prime}:P^\delta<l\le z\},\qquad
 H=\sum_{l\in\mathcal J}1/l=\log(1/(40\delta))+o(1)
\]
by Mertens' theorem. All estimates used to choose $\delta$ have absolute implied constants, though their starting point can depend on $\delta$.

\begin{lemma}\label{inverse}
Let $P/3<h<P$ be integral and let $I\subset[P/3,P]$ be an interval of integers of length at most $h$. Fix $\eta\in\{1,-1\}$. For $x\in I$, $(x,h)=1$, take $1\le y<h$ with $xy\equiv\eta\bmod h$. Write
\[
 \mathcal J_h=\{l\in\mathcal J:l\nmid h\},\quad
 H_h=\sum_{l\in\mathcal J_h}1/l,\quad
 W(y)=\sum_{l\in\mathcal J_h}(\mathbf{1}_{l\mid y}-1/l).
\]
Then, uniformly in $h$ and $I$,
\begin{equation}\label{variance}
 \sum_{\substack{x\in I,\ (x,h)=1\\2x+1\ {\rm prime}}} W(y)^2
 \ll \frac{P H_h}{\log P}+P^{3/5+o(1)} .
\end{equation}
\end{lemma}
\begin{proof}
Let $d,e\le z^2$, $(de,h)=1$ and $e$ odd. The number of such inverse pairs, without primality but with $d\mid y$ and $e\mid 2x+1$, is
\begin{equation}\label{rect}
 \frac{V}{de}+O(P^{1/2+o(1)}),\qquad
 V=\frac{\varphi(h)}{h^2}|I|(h-1).
\end{equation}
Indeed, setting $x=a+et$ with $2a+1\equiv0\bmod e$, $y=ds$, gives
$(t+ae^{-1})s\equiv\eta(de)^{-1}\bmod h$. We need only a fixed rectangle with side lengths $|I|/e+O(1)$ and $(h-1)/d+O(1)$. For completeness, the Fourier argument of Lemma~\ref{box} works for any modulus $h$ and any unit $c=\eta(de)^{-1}$ on the right. In its Fourier sum replace $K_M(a,-b)$ by $K_h(a,cb)$. The classical complete Kloosterman bound \cite[eq.~(1)]{Shp} gives
\[
 |K_h(a,cb)|\ll h^{1/2+o(1)}\gcd(a,b,h)^{1/2}.
\]
As in that lemma, including the axes, the nonzero frequencies contribute at most
\[
 h^{1/2+o(1)}\log^2(2h)\sum_{D\mid h}D^{-1/2}
 \le h^{1/2+o(1)}\log^2(2h)\tau(h)=P^{1/2+o(1)}.
\]
The zero frequency gives \eqref{rect} with rounding error $O(1)$. This argument allows arbitrary starting residues and does not require $(d,e)=1$.

For clarity we construct the upper weights. Let $\mathcal D$ consist of squarefree $j\le z$ coprime to $2h$ and set $G=\sum_{j\in\mathcal D}1/\varphi(j)$. Define
\[
 b_j=\frac{\mu(j)}{G\varphi(j)},\qquad
 \lambda_f=f\sum_{\substack{j\in\mathcal D\\ f\mid j}}\mu(j/f)b_j
 \quad(f\in\mathcal D).
\]
Then $\lambda_1=1$, $|\lambda_f|\le f/\varphi(f)\le P^{o(1)}$, and by inversion
$\sum_{f\in\mathcal D,\,j\mid f}\lambda_f/f=b_j$ for $j\in\mathcal D$. Expanding the gcd by $\sum_{j\mid (f,g)}\varphi(j)$ gives
\[
 \sum_{f,g\in\mathcal D}\frac{\lambda_f\lambda_g}{[f,g]}
 =\sum_{j\in\mathcal D}\varphi(j)b_j^2=1/G ,
\]
where brackets denote least common multiple. Grouping by radical, then separating off all prime factors of $2h$, gives
\[
 G\ge\sum_{\substack{j\le z\\(j,2h)=1}}\frac1j
 \ge\frac{\varphi(2h)}{2h}\sum_{j\le z}\frac1j .
\]
For the first inequality use $\sum_{\operatorname{rad}(j)=d}1/j=1/\varphi(d)$ for squarefree $d$. For the second, the reciprocal sum over integers supported on primes dividing $2h$ is $2h/\varphi(2h)$. In particular $V/G\ll P/\log P$ uniformly.

Majorize the prime indicator by $(\sum_{f\in\mathcal D,\,f\mid 2x+1}\lambda_f)^2$, which equals one on the primes in question. Expand it together with $W(y)^2$ and apply \eqref{rect} with $e=[f,g]$ and $d$ equal to $1$, a prime, or the least common multiple of two primes in $\mathcal J_h$. The main terms for distinct primes $l,l'$ cancel since $1/[l,l']=1/(ll')$. The remaining main term is
\[
 \frac VG\sum_{l\in\mathcal J_h}(1/l-1/l^2).
\]
The total error is $O(z^4P^{1/2+o(1)})$, proving \eqref{variance}.
\end{proof}

\begin{lemma}\label{colors}
For a suitable fixed $\delta$ one can retain $\gg P^2/\log^2P$ admissible pairs with the following property. For each retained pair some $l\in\mathcal J$ divides its $k$ and divides no retained $m$. Likewise some $l'\in\mathcal J$ divides its $q$ and divides no retained $u$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{inverse} first with $(h,x,y,\eta)=(u,m,k,1)$, then with $(m,u,q,-1)$, taking the whole corresponding interval of $x$ and dropping the progression condition on $2x+1$. Both intervals have length less than $h$. Uniformly $H-H_h\le P^{-\delta}/\delta$ since $h<P$. If $y$ has no prime divisor in $\mathcal J$ then $W(y)=-H_h$. For $H\ge 2$ and $P$ sufficiently large in terms of $\delta$, we have $H_h\ge H/2$. Dividing \eqref{variance} by $H_h^2$ and summing over $O(P/\log P)$ allowed moduli in each application bounds the total failures by
\[
 \ll \frac{P^2}{H\log^2P}+o(P^2/\log^2P).
\]
Fix $\delta$ so small that the first term, with its absolute implied constant, is less than one quarter of the asymptotic main term in Lemma~\ref{many} for all sufficiently large $P$. This is possible since $\log(1/(40\delta))$ tends to infinity as $\delta$ decreases to zero. Keep this $\delta$ fixed throughout the rest of the proof.

We also discard pairs where $l\mid x,y$ for some $l\in\mathcal J$ in either application. Such $l$ is coprime to $h$. Dividing both variables by $l$ gives a rectangle with product congruent to $\eta l^{-2}\bmod h$. The same rectangle estimate, even without primality, gives per modulus
\[
 \ll P\sum_{l>P^\delta}l^{-2}+zP^{1/2+o(1)}
 =o(P/\log P).
\]
Thus a positive proportion remains. Choose one witness prime for each of $k$ and $q$ for each remaining pair.

Color the primes in $\mathcal J$ independently red or blue with equal probabilities. Retain a pair only if its witness for $k$ is red and all prime divisors of its $m$ in $\mathcal J$ are blue. Use a second independent coloring for $q,u$ with the same rule. Each pair survives with probability at least $2^{-2-2/\delta}$, since each of $m,u$ has at most $1/\delta$ such divisors and its own witness is distinct from them. Fix colorings attaining at least the expected number. All retained $m$ avoid every red witness in the first coloring, and the second coloring does the same for $u$. Independence between survival events for different pairs is not needed.
\end{proof}

\section{A divisor estimate for shifted primes}
For $\mathcal V=\mathcal M$ or $\mathcal U$, put $D_{\mathcal V}(v)=\#\{a\in\mathcal V:a\mid v\}$ for $v\ge1$.
\begin{lemma}\label{oneside}
Uniformly for $Y\ge1$,
\[
 \sum_{a\in\mathcal V}\frac1{\varphi(a)}\ll\frac1{\log P},
 \qquad
 \sum_{v\le Y}D_{\mathcal V}(v)^2\ll\frac{Y}{\log P}.
\]
\end{lemma}
\begin{proof}
Write $C(d)=\#\{a\in\mathcal V:d\mid a\}$. For $d\le\sqrt P$, Brun--Titchmarsh for $1\bmod 2d$ gives
$C(d)\ll P/(\varphi(d)\log P)$. For $d>\sqrt P$ use $C(d)\ll P/d$ up to $P$. Hence
\[
 \sum_{a\in\mathcal V}\frac1{\varphi(a)}
 \ll P^{-1}\sum_{d\le P}\frac{\mu^2(d)C(d)}{\varphi(d)}
 \ll\frac1{\log P}.
\]
Here $a/\varphi(a)=\sum_{d\mid a}\mu^2(d)/\varphi(d)$ and $\varphi(d)\gg d^{3/4}$ suffices.

For the second assertion it is enough to show
\begin{equation}\label{lcm}
 \sum_{a,b\in\mathcal V}\frac1{[a,b]}\ll1/\log P,
\end{equation}
since $[a,b]$ has at most $Y/[a,b]$ multiples up to $Y$. The diagonal costs $O(1/\log P)$. For $(a,b)\le\sqrt P$ we obtain at most
\[
 \ll P^{-2}\sum_{d\le\sqrt P}d C(d)^2
 \ll(\log P)^{-2}\sum_{d\le\sqrt P}d/\varphi(d)^2\ll1/\log P.
\]
In fact for any fixed $j>0$ the mean of $(d/\varphi(d))^j$ is bounded, by expanding its Euler factors and using
$\prod_l(1+((1-1/l)^{-j}-1)/l)<\infty$ over primes. Partial summation gives the last bound.

For $d=(a,b)>\sqrt P$ put $a=dr$, $b=ds$ with $r\ne s$. Group by $T\le\max(r,s)<2T$ for powers of two $T\le\sqrt P$. Then $r,s\asymp T$, $d\asymp P/T$ and $1/[a,b]\ll1/(PT)$. The upper-bound sieve for the two forms $2rd+1,2sd+1$ \cite[Theorem 2.5]{Ford} bounds the number of possible $d$ by
\[
 \ll \frac{P}{T\log^2 P}
 \left(\frac{\Delta}{\varphi(\Delta)}\right)^2,
 \qquad \Delta=8rs|r-s|.
\]
The forms are admissible since $d=0$ avoids all prime divisors, and $\log(P/T)\ge\tfrac12\log P$. The last factor has bounded average over these $r,s$. Indeed, with $F(t)=(t/\varphi(t))^2$ it is at most $4F(r)F(s)F(|r-s|)$. Apply H\"older with exponents $3,3,3$, the mean bound for $j=6$ and the fact that each positive difference occurs $O(T)$ times. Thus each block contributes $O(1/\log^2P)$, proving \eqref{lcm}.
\end{proof}

\section{Two mixed moments and distinct degrees}
The analytic input is the following consequence of Fouvry and Radziwi\l\l\ \cite[Corollary 1.1(ii)]{FR}. We state the ranges to make clear why a level beyond $1/2$ is useful. Write $\tau_j$ for the ordered $j$-fold divisor function. If $|\alpha_v|\le\tau_j(v)$, $|\beta_l|\le\tau_j(l)$ on $V<v\le2V$, $B<l\le2B$, respectively, and $\beta$ satisfies their Siegel--Walfisz condition, then for $a=\pm1$ and any fixed $A>0$,
\begin{equation}\label{fr}
 \sum_{Q\le h\le2Q}
 \left|\sum_{\substack{x<vl\le2x\\vl\equiv a\bmod h}}\alpha_v\beta_l
 -\frac1{\varphi(h)}\sum_{\substack{x<vl\le2x\\(vl,h)=1}}\alpha_v\beta_l\right|
 \ll_{A,j,\varepsilon}x(\log x)^{-A}
\end{equation}
for $V,B\ge2$, $VB/2\le x\le4VB$ and
\[
 \exp((\log x)^\varepsilon)\le B\le x^{7/90-\varepsilon},
 \qquad Q\le x^{53/105-\varepsilon}.
\]
The inner sums here retain the indicated supports. We use only the prime indicator for $\beta$. It satisfies the condition by Siegel--Walfisz \cite{Dav} for logarithmically small moduli and the trivial progression bound for larger moduli. More precisely, for progressions of modulus $b>(\log B)^{2A+4}$ both terms in the defining discrepancy are bounded by $O(B/b+1+B/\varphi(b))=O_A(B/(\log B)^A)$, since $\varphi(b)\gg b^{1/2}$. The extra restriction $(l,r)=1$ in \cite[Definition 1]{FR} removes at most $\omega(r)$ primes, absorbed by the allowed divisor factor, where $\omega$ counts distinct prime divisors.

\begin{lemma}\label{mixed}
For $(\mathcal V,\mathcal W)=(\mathcal M,\mathcal U)$ or $(\mathcal U,\mathcal M)$ and $a=\pm1$,
\[
 \sum_{h\in\mathcal W}
 \sum_{\substack{l\in\mathcal J,\ v\ge1\\P^{1.995}<lv\le P^2\\lv\equiv a\bmod h}}
 D_{\mathcal V}(v)^2\ll_\delta \frac{P^2}{\log^2P}.
\]
\end{lemma}
\begin{proof}
Cover the product range by disjoint dyadic intervals $(x,2x]$ starting at $P^{1.995}$, enlarging the upper end to at most $2P^2$. Cover $\mathcal J$ by primes in disjoint dyadic intervals $(B,2B]$ starting at $P^\delta$ and ending at most at $2z$. Dropping the endpoint restrictions is harmless by positivity. Split $v$ into dyadic intervals as well. For a nonempty block $VB/2\le x\le4VB$ and $V\gg P^{1.995}/z$. Take $Q=9P/20$. Both sets of moduli lie in $[Q,2Q]$ for $P>10$, since each modulus is greater than $(P-1)/2$ and less than $0.7P$.

Use $\alpha_v=D_{\mathcal V}(v)^2\le\tau(v)^2\le\tau_4(v)$ and $\beta_l=\mathbf{1}_{l\ {\rm prime}}$. For $\varepsilon=1/1000$,
\[
 1/1.995<53/105-\varepsilon,\qquad
 1/(40\cdot1.995)<7/90-\varepsilon .
\]
The lower bound on $B$ in \eqref{fr} holds eventually for every fixed $\delta>0$. These inequalities apply uniformly down to $x=P^{1.995}$. The coefficient $D_{\mathcal V}(v)^2$ depends on $P$ but is independent of $h$ and $l$. The absolute values permit restriction to $h\in\mathcal W$. Taking $A=8$ absorbs even $O(\log^3P)$ blocks. On summing the main terms we discard the coprimality condition and apply Lemma~\ref{oneside} twice. They contribute at most
\[
 \sum_{h\in\mathcal W}\frac1{\varphi(h)}
 \sum_{\substack{P^\delta<l\le2z\\l\ {\rm prime}}}
 \sum_{v\le2P^2/l} D_{\mathcal V}(v)^2
 \ll\frac{P^2}{\log^2P}
 \sum_{\substack{P^\delta<l\le2z\\l\ {\rm prime}}}\frac1l
 \ll_\delta\frac{P^2}{\log^2P}.
\]
\end{proof}

\clearpage
\begin{proof}[Proof of Theorem~\ref{main}]
Take the pairs from Lemma~\ref{colors}. Remove those with $n\le 2P^{1.995}$. Since $m\mid n$ and $u\mid n-1$, each $n$ occurs at most $\tau(n)\tau(n-1)=P^{o(1)}$ times by the standard divisor bound. We retain $\gg P^2/\log^2P$ pairs.

For each remaining $n$ let $r_n$ count retained pairs representing it, and let $a_n,b_n$ count the different $m,u$, respectively, among those pairs. Thus $r_n\le a_nb_n$. These are counts of retained coordinates only. Choose one first-coloring witness $l$ from any such pair. Then $l\mid n$ and $l$ divides none of the retained $m$. Consequently every one of the $a_n$ divisors divides $v=n/l$, while each of the $b_n$ moduli divides $lv-1$. The choice $n\mapsto(l,v)$ is injective. Hence
\[
 \sum_n a_n^2 b_n
 \le\sum_{u\in\mathcal U}
 \sum_{\substack{l\in\mathcal J,\ P^{1.995}<lv\le P^2\\lv\equiv1\bmod u}}
 D_{\mathcal M}(v)^2\ll_\delta P^2/\log^2P.
\]
We have removed the color restriction by positivity \emph{before} applying Lemma~\ref{mixed}. With a second-coloring witness take $v=(n-1)/l$, so $lv\equiv-1\bmod m$ and $lv>P^{1.995}$. The same argument gives $\sum_n a_nb_n^2\ll_\delta P^2/\log^2P$.

If $S$ counts the represented $n$, H\"older's inequality yields
\[
 \frac{P^2}{\log^2P}\ll\sum_n r_n
 \le\sum_n a_nb_n
 \le S^{1/3}\left(\sum_n a_n^2b_n\right)^{1/3}
              \left(\sum_n a_nb_n^2\right)^{1/3}.
\]
Thus $S\gg P^2/\log^2P$. Set $P=\sqrt X$. The distinct degrees $2n$ are at most $X$ and satisfy Theorem~\ref{pair}, proving the claim.
\end{proof}

\paragraph{Scope of the count.}
For the ranges in Section~\ref{start}, Lemma~\ref{many} gives a matching upper bound of order $P^2/\log^2 P$ for the number of available pairs. Thus the passage to distinct degrees loses at most a constant factor in order of magnitude. This comparison concerns the construction alone. It yields no upper bound of this order for $A(X)$.

\clearpage
\section{Examples and scope}
For $M=8$ and $p=7$ we get $q=5$ and $N=32$. In this case the action on the $16$ pairs has an element of type $(9)(2)^3(1)$. The first six distinct degrees in the dyadic family are
\[
 32,\quad128,\quad512,\quad2048,\quad8192,\quad12800.
\]
For the first five, irreducibility already follows from the classical power-of-two case \cite{Carlitz}. Our criterion also determines the full Galois group. The first such degree in the dyadic family with an odd prime divisor is $12800=2^9\cdot25$, obtained from $(M,p,q)=(256,163,79)$ since $81\cdot79+1=6400=25\cdot256$. In particular
\[
 \Gal(B_{12800}/\Q)\cong C_2\wr S_{6400}.
\]
Irreducibility in this example also follows from $12800=50(257-1)$. By contrast, the dyadic triple $(4096,3559,3525)$ gives $N=12541952=2^{13}\cdot1531$. The primes $l$ with $l-1\mid N$ are $2,3,5,17,257$, with respective digit sums $9,20,16,64,512$. Thus none gives digit sum $l-1$, which would require $l-1\mid N$.

The list through $12800$ is a finite illustration. To verify completeness one need only check powers $M\le6400$ because $M\mid N/2$, and all eligible primes $p<M$.

The table counts primes $M/2<p<M$ congruent to $7\bmod12$, pairs passing the criterion, and distinct degrees among those pairs. This wider interval is used for illustration. The proof of Theorem~\ref{count} only needs primes near its upper endpoint.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$M$ & Primes & Passing pairs & Distinct degrees\\
\midrule
$2^7$ & 4 & 3 & 3\\
$2^8$ & 6 & 5 & 5\\
$2^{10}$ & 20 & 14 & 12\\
$2^{12}$ & 64 & 49 & 45\\
$2^{14}$ & 221 & 163 & 143\\
$2^{16}$ & 750 & 565 & 501\\
$2^{18}$ & 2677 & 2028 & 1763\\
$2^{20}$ & 9660 & 7216 & 6394\\
\bottomrule
\end{tabular}
\end{center}

For comparison, the following counts use the two intervals of Section~\ref{start} before coloring. The last column gives the largest number of admissible pairs representing any one degree in the row.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$P$ & All pairs & Admissible & Distinct degrees & Maximum\\
\midrule
$1\,000$ & 24 & 22 & 22 & 1\\
$10\,000$ & 1225 & 1101 & 1068 & 2\\
$30\,000$ & 11100 & 9895 & 9482 & 4\\
$100\,000$ & 87360 & 76671 & 73425 & 9\\
\bottomrule
\end{tabular}
\end{center}
The accompanying script \texttt{anc/verify.py} reproduces these counts and checks the coefficient congruences for several small examples using rational arithmetic. None of the proofs relies on the computations. The upper bound in Theorem~\ref{count} applies only to the degrees certified by Theorem~\ref{crit}. It gives no upper bound for the number of degrees with full Galois group outside the family.

\paragraph{Use of AI.}
OpenAI's ChatGPT assisted with developing and checking the arguments, searching the literature, writing the script and drafting this manuscript.

\end{document}